\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[margin=30mm,top=28mm,bottom=29mm,footskip=14mm]{geometry}
\usepackage{xcolor}
\definecolor{refblue}{HTML}{174965}
\usepackage[colorlinks=true,urlcolor=refblue,citecolor=refblue,linkcolor=refblue]{hyperref}
\hypersetup{pdftitle={The maximum number of k-full terms in a primitive arithmetic progression},
  pdfauthor={Federico Fidanza},pdfsubject={Number theory}}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\rad}{rad}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\A}{A_k}
\newcommand{\U}{R_k}
\newcommand{\Z}{\mathbb Z}
\title{\vspace{-2.15em}\Large\bfseries The maximum number of $k$-full terms in\\[3pt]
a primitive arithmetic progression}
\author{Contributed by Federico Fidanza}
\date{\small Preprint}
\begin{document}
\maketitle
\vspace{-1.8em}
\begin{center}\small
\textit{This paper was written in collaboration with GPT 6.3-astra.}\\[2pt]
{\footnotesize The respective contributions are described on page~\pageref{ai-use}.}
\end{center}
\vspace{-0.7em}

\begin{abstract}
A positive integer is $k$-full if every prime in its factorization occurs
at least $k$ times. From OpenAI's joint radical bound over the rationals
we deduce the exact maximum number of $k$-full terms in a primitive
arithmetic progression of $N$ positive integers, for fixed $k\ge2$ and all
sufficiently large $N$. The first $N$ positive integers attain the maximum unless
$k=2$ and at least two of the next three integers are squarefull. In that
case the interval starting at $4$ gains one term and is optimal. We
classify all maximizing progressions and show that the number of lengths
up to $X$ for which the first interval fails to be the unique maximizer
has order $X^{1/k}$. The deduction is formalized in Lean~4. We checked
its application to OpenAI's external formal proof locally.
\end{abstract}

\section{The maximum}

Fix an integer $k\ge2$. By convention $1$ is $k$-full. The $2$-full
integers are also called squarefull or powerful. For positive integers
$a,q,N$, call the progression with terms $a+qj$ for $0\le j<N$
\emph{primitive} if $\gcd(a,q)=1$. Write
\[
  \A(a,q,N)=\#\{0\le j<N : a+qj \text{ is } k\text{-full}\},\qquad
  Q_k(N)=\A(1,1,N).
\]
Set $\A(a,q,0)=0$ and $Q_k(0)=0$. Define
\[
 e_k(N)=\begin{cases}
  1 & k=2\ \text{and}\ A_2(N+1,1,3)\ge2,\\
  0 & \text{otherwise},
 \end{cases}
 \qquad
 C_k=\begin{cases} 8 & k=2,\\ 2^k & k\ge3.\end{cases}
\]

\begin{theorem}\label{exact}
Assume the joint radical bound over $\QQ$ in dimensions one and six
as in Section~\ref{short}.
For each $k\ge2$ there exists $L(k)$ such that for every $N\ge L(k)$,
\begin{equation}\label{formula}
    \max_{\substack{a,q\ge1\\\gcd(a,q)=1}} \A(a,q,N)
                    = Q_k(N)+e_k(N).
\end{equation}
One maximizing pair is $(1,1)$ if $e_k(N)=0$ and $(4,1)$ if $e_k(N)=1$.
Every primitive progression with $q>1$ has strictly fewer than $Q_k(N)$
qualifying terms. A primitive progression attains \eqref{formula}
if and only if
\begin{equation}\label{ties}
   q=1,\qquad a\le C_k,\qquad
   \A(N+1,1,a-1)=Q_k(a-1)+e_k(N).
\end{equation}
For $k=2$ both values of $e_2(N)$ occur for arbitrarily large $N$.
\end{theorem}

\newpage
\subsection*{Uniform estimates and the reduction to finitely many pairs}

We retain the hypothesis of Theorem~\ref{exact} throughout.
The step and initial term can grow without restriction as $N$ varies.
We first control how far they can grow while maintaining a positive
fraction of $N^{1/k}$ qualifying terms. Throughout, $a,q,N$ are positive
integers with $\gcd(a,q)=1$, unless a zero length is explicitly allowed.
Write $\U(q)=\#\{u\in\Z/q\Z : u^k=1\}$, with $\U(1)=1$.
Put
\[
 s=1/k,\qquad \delta=s^2/400,\qquad t=s-\delta,\qquad M=\max(q,a/N).
\]

\begin{theorem}\label{main}
Uniformly in $a,q,N$,
\begin{equation}\label{eq:upper}
  \A(a,q,N)\ll_k \U(q) N^s M^{s-1} + N^t .
\end{equation}
For every $q,N$ we also have
\begin{equation}\label{eq:lower}
  \A(1,q,N)\ \ge\ \U(q)\left\lfloor (qN)^s/q\right\rfloor .
\end{equation}
\end{theorem}

\begin{theorem}\label{inverse}
For every $c>0$ there is $B=B(k,c)\ge1$ such that
\[
    N>B,\quad \A(a,q,N)\ge cN^s
       \quad\Longrightarrow\quad q\le B,\quad a\le BN .
\]
Conversely, for each $B\ge1$ there are $c=c(k,B)>0$ and $L=L(k,B)$
such that for $N>L$, the conditions $q\le B$ and $a\le BN$ imply
$\A(a,q,N)\ge c N^s$.
\end{theorem}

\begin{theorem}\label{finite}
There is an integer $P=P(k)\ge1$ such that, if $N>P$ and either
$a>P$ or $q>P$, some coprime integers $1\le b\le r\le P$ satisfy
\[
                    \A(a,q,N)<\A(b,r,N).
\]
\end{theorem}

\paragraph{How the exact answer follows.}
Theorem~\ref{finite} reduces the comparison with the first $N$ integers
to a fixed finite set. For each fixed step $q>1$ we prove a strict
inequality by constructing disjoint families of $k$-full integers from
the possible factors in one residue class. The construction for
squarefull integers when $8\mid q$ uses four explicit multipliers.
A spacing argument then controls the gain from shifting the initial
interval by any bounded amount. Only the first three integers beyond
$N$ can affect the value of the maximum. Section~\ref{interval} gives lower bounds
on $L(2)$ and $L(3)$. The proof gives no explicit sufficient threshold.

\newpage
\section{Scope and earlier work}

We restrict the progression to positive integers. Without coprimality,
the first $N$ positive multiples of $(N!)^k$ are all $k$-full.
For $q=1$, \eqref{eq:upper} implies Chan's Conjecture~1 \cite[arXiv v1]{Chan}.
Indeed, the integers in $(x,x+y]$, for $1\le y\le x$, lie in the progression
with $a=\lfloor x\rfloor+1$ and $N=\lceil y\rceil\le 2y$.

\paragraph{Independent work on the maximizing step.}
Our proofs of the step-one result and the uniform bound, and their
Lean formalizations, were developed entirely independently of Pineda
Montoya~\cite{PM}. An AI review drew attention to the overlap.
The draft under review already contained the exact formula, the
classification of maximizers, the frequency estimate and their Lean proofs.

Under either of two hypotheses, one of which is a joint radical bound
in all dimensions \cite[Hypothesis~2.10]{PM}, Pineda Montoya proves a
uniform asymptotic formula. With no exceptional primes, his Theorem~2.15
gives the sharper remainder $O_{k,\eps}(N^{1/(k+1)+\eps})$.
His Theorem~2.17 gives the asymptotic maximum and shows that every
maximizer has step one for large $N$. It also treats signed terms, with
a different leading constant. He explicitly notes the implication for
Chan's conjecture. We claim no priority for these shared conclusions.

The uniform formula in \cite{PM}, applied to the shorter of the shift
and the interval length in \eqref{shift}, also suggests a short route to
excluding large shifts. Our proof proceeds by a finite reduction and a
direct comparison using disjoint families of $k$-full numbers
(Sections~\ref{mult}--\ref{elim}). We determine the exact correction
to $Q_k(N)$, all optimal starting points and the order of the number of
exceptional lengths. No result from \cite{PM} is used in the proof.

\paragraph{Geometric input.}
The deductions in this paper use the rational cases in dimensions six and one
of the joint radical bound \cite{Formal}. Its external proof uses
arithmetic tensor geometry \cite{ATG,Vojta}. We use the resulting
inequality, with each prime counted once across the coordinates.
We are unaware of peer review of the external AI-generated proof.
Page~\pageref{ai-use} describes the local kernel checks.

The shared factor in Section~\ref{short} has a close precedent in the
last paragraph of the proof of van Rijn's Lemma~2.1 \cite{Rijn}.
For $b=a+qm<n=a+qj$, set $g=\gcd(n,b)$. Then $g\mid j-m$ and
the primitive triple $(b/g,q(j-m)/g,n/g)$ has radical dividing
$(q\,\rad b)(\rad n)(j-m)/g$. The first factor is common to all $n$
for fixed $b$. We give the direct argument used in Lean.
See also \cite{Grid,Triples} for interpolation and spacing.

\paragraph{Related counting questions.}
For short intervals and residue classes see \cite{Chan,ChanAP,DKLS}.
Bajpai, Bennett and Chan \cite{BBC} study progressions consisting entirely
of $k$-full numbers. For the related problem of counting perfect powers
see \cite{GJX,CMY,Kra,Nil}. Under hypothesis V, Nilsson \cite[Theorem~1]{Nil}
determines an eventual maximum for powers. Section~4 sums a local root
count as in his equation~(8) over the extra factors in a $k$-full integer.

\newpage
\section{The geometric estimate for a short block}\label{short}

Suppose $qN\le a$ and put $\theta=1/(1+s)+s/100$ and $\eps=s/100$.
We allow $0\le j\le N$ in the block estimates, including the last endpoint.
We first prove
\begin{equation}\label{eq:short}
  \#\{0\le j\le N : a+qj\text{ is }k\text{-full}\}
       \ll_k N^t\qquad\text{if }N\le a^\theta .
\end{equation}

The joint radical bound we use says that for each $0<\eps<1$
there are a constant $C$ and a nonzero polynomial
$P\in\QQ[X_1,\ldots,X_6]$ such that all six-tuples of rational numbers
$z_i=u_i/v_i>1$ in lowest terms with $v_i>0$ satisfy
\[
 (1-\eps)\sum_i \log u_i
    \le C+\log\rad\left(\prod_i u_iv_i(u_i-v_i)\right)
       \quad\text{if } P(\boldsymbol z)\ne0.
\]
The one-variable case used in Section~\ref{space} is the same inequality
with a single ratio and a univariate exceptional polynomial.
The field cost is constant. The height is $\log u_i$ and a prime
contributes at most once to the joint radical. The formal proof in
\texttt{APHeight.lean} bounds the contribution at each finite place
and uses the product formula.

Group the eligible indices by $\lfloor j/\lceil N^{1-t}\rceil\rfloor$.
There are at most $1+N^t$ groups. In one nonempty group let $m$ be
the smallest index and $b=a+qm$. Choose any six other indices $j_i$
in the group, with repetitions allowed. Put $n_i=a+qj_i$,
$g_i=\gcd(n_i,b)$ and $z_i=n_i/b$. As above $g_i\mid j_i-m$.
The radical in the last display divides
\[
       q\,\rad b\prod_i\left(\rad n_i\,\frac{j_i-m}{g_i}\right).
\]
Since $u_i=n_i/g_i$, collecting the logarithms of the $g_i$ on the
right leaves $-\eps\sum_i\log g_i\le0$. Use $\rad n\le n^s$
for $k$-full $n$ and $j_i-m<N^{1-t}$. Writing $A=\log a$ and
$L=\log N$, a tuple outside the zero set would give
\[
  6(1-\eps)A\le C+\log q+7s(\log 2+A)+6(1-t)L.
\]
Now $\log q\le A-L$ and $L\le\theta A$. Thus
\[
  [5-7s-6\eps-(5-6t)\theta]A\le C+7s\log 2.
\]
The bracket is positive. Replacing $t$ by $s$ gives
$s(389-705s+6s^2)/(100(1+s))>s/5$ for $0<s\le1/2$.
The loss $6\delta\theta$ is less than $s/5$.

For bounded $a$, the trivial bound $N+1\le a+1$ suffices.
Otherwise $P$ vanishes on the sixfold Cartesian power of the set of
ratios greater than one.
A nonzero polynomial of total degree $D$ cannot vanish there if the
set has more than $D$ elements, by successive univariate interpolation.
Each group therefore has bounded size. This proves \eqref{eq:short}.

\newpage
\section{The complementary block}

For any integer $m\ge1$, the congruence $m v^k\equiv a\pmod q$ has
at most $\U(q)$ solutions modulo $q$. Indeed every solution is a unit.
Dividing by any one solution injects the set of solutions into the
$k$-th roots of unity.

We also use $\U(q)\ll_{k,\alpha}q^\alpha$ for every $\alpha>0$.
Here are details of the bound used in Lean. Modulo a prime power $Q$
there is a unit $g$ of order $d\ge Q/4$. For an odd prime use the
cyclicity of the unit group. For $Q=2^e$, $e\ge2$, take $g=5$, of
order $2^{e-2}$. The case $Q=2$ is immediate. The map
\[
  (v,i)\longmapsto vg^i,\qquad v^k=1,\quad 0\le i<\lceil d/k\rceil
\]
is injective. Raising to the $k$-th power determines $ik$ in $[0,d)$.
Consequently $\U(Q)\le4k$. The Chinese remainder theorem yields
$\U(q)\le(4k)^{\omega(q)}$, where $\omega(q)$ counts distinct prime
divisors. For primes $p\ge(4k)^{1/\alpha}$ use $4k\le p^\alpha$,
absorbing the finitely many smaller primes in the constant.

Still assume $qN\le a$. Each $k$-full $n\in[a,a+qN]$ can be written
\[
      n=v^k m,\qquad m=\prod_{r=1}^k c_r^{k+r},\qquad v,c_r\ge1.
\]
For a prime exponent $kh+r$ with $0<r<k$, put the prime into $c_r$
and its $(h-1)$-st power into $v$. Exponents divisible by $k$ go
entirely into $v^k$. One may take $c_k=1$. Let $\mathcal M$ denote
the set of distinct such products $m\le2a$, allowing all $c_r$.
For $u>1/(k+1)$ we have
\[
   \sum_{m\in\mathcal M}m^{-u}
        \le\prod_{r=1}^k\sum_{c\ge1}c^{-(k+r)u}\ll_{k,u}1.
\]

For each $m$, the permitted $v$ lie in an interval of length at most
$qNa^{s-1}m^{-s}$, since $(1+qN/a)^s\le1+qN/a$. Each residue class of
$v$ therefore contributes at most $Na^{s-1}m^{-s}+1$.
Sum the first term at $u=s$. For the second use
$1\le(2a)^u m^{-u}$ at $u=s/(1+s)+\delta$.
The resulting bound for the block is
\begin{equation}\label{blocksum}
   \ll_k \U(q) N a^{s-1} + q^\delta a^{s/(1+s)+\delta}.
\end{equation}
The first term retains the full local factor. The estimate
$\U(q)\ll_k q^\delta$ was used only for the second.

\newpage
\section{Summation and the inverse bound}

Continue to assume $qN\le a$. Let $W>0$ satisfy $WN\le a$. If $N\ge a^\theta$, then
\[
 q^\delta a^{s/(1+s)+\delta}
 \le a^{s/(1+s)+2\delta}\le N^t .
\]
Indeed $t\theta=s/(1+s)+(4-\theta)\delta$ and $\theta\le2$.
Also $Na^{s-1}\le N^s W^{s-1}$. Combining \eqref{eq:short} and
\eqref{blocksum} proves a block bound $B_k F_W(N)$, where
\[
        F_W(N)=\U(q)N^s W^{s-1}+N^t.
\]
This bound applies when both $qN\le a$ and $WN\le a$.

For an arbitrary progression retain just $W\le\max(q,a/N)$.
We show $\A(a,q,N)\le C'_k F_W(N)$ by induction, with
$C'_k=1+B_k/(2^t-1)$. The case $N=1$ follows from $F_W(1)\ge1$.
For $N\ge2$ put $h=\lfloor N/2\rfloor$. The first $h$ indices
satisfy the induction hypothesis with the same $W$. The others are
contained in the block with initial term $a+qh$ and indices
$0,\ldots,h$. Both $qh$ and $Wh$ are at most $a+qh$. Thus the total is
\[
      \le(C'_k+B_k)F_W(h)\le C'_k\,2^t F_W(h)\le C'_k F_W(N).
\]
Taking $W=M$ proves \eqref{eq:upper}.

To see \eqref{eq:lower}, take the first $\lfloor(qN)^s/q\rfloor$
complete blocks of $q$ consecutive positive integers. In each, exactly
$\U(q)$ bases $v$ have $v^k\equiv1\pmod q$. Their distinct $k$-th
powers are at most $qN$, hence are terms of the progression beginning
at $1$. In particular $\A(1,1,N)\ge\lfloor N^s\rfloor\ge N^s/2$.

\paragraph{The necessary conditions in Theorem~\ref{inverse}.}
Using $\U(q)\ll_k q^{1/4}$, $q\le M$ and $s\le1/2$ in
\eqref{eq:upper} gives
\begin{equation}\label{decay}
       \A(a,q,N)\le D_k N^s \big(M^{-1/4}+N^{-\delta}\big).
\end{equation}
This proves the uniform $O_k(N^s)$ bound, and for fixed $c>0$ the
right hand side is strictly smaller than $cN^s$ if $N$ and $M$ both
exceed
\[
    B=\max\{1,(2D_k/c)^4,(2D_k/c)^{1/\delta}\}.
\]
In particular, for all sufficiently large $N$, any primitive
progression matching or beating the count on $1,\ldots,N$ has bounded
step and initial term $O_k(N)$. In Section~\ref{elim} we show that the only possible maximizing step
is $1$.

\newpage
\section{A construction in every bounded range}

We prove the converse in Theorem~\ref{inverse}. Suppose $q\le B$,
$a\le BN$ and $B\ge1$. Choose $r=q+(a\bmod q)$ and let
$u\in\{0,\ldots,q-1\}$ represent the inverse of $a$ modulo $q$.
For $q=1$ take $u=0$. Put
\[
        m=r^{k+1},\qquad H=(2B)^{k+1},\qquad
        x=(a/m)^s,\qquad y=((a+N)/m)^s .
\]
Then $1\le m\le H$. For every integer $j$ with
\[
      \lfloor x/q\rfloor<j\le \lfloor y/q\rfloor-1,
\]
the positive integer $v=u+qj$ satisfies $x<v<y$. The resulting
integer $m v^k$ is $k$-full. Moreover
\[
     m v^k=r(rv)^k\equiv a\pmod q,\qquad a<mv^k<a+N\le a+qN .
\]
The values are distinct. Counting the indices in the displayed range
shows
\begin{equation}\label{construct}
      \A(a,q,N)+2\ \ge\ (y-x)/q .
\end{equation}
Set $\lambda=B/(B+1)<1$. The hypothesis $a\le BN$ gives
$a/(a+N)\le\lambda$, hence $x\le\lambda^s y$.
Since $y\ge(N/H)^s$, we obtain
\[
   \A(a,q,N)+2\ge dN^s,\qquad
     d=\frac{1-\lambda^s}{B H^s}>0 .
\]
For $N>(4/d)^{1/s}$ this gives $\A(a,q,N)\ge(d/2)N^s$, as required.
This direction is elementary.

\section{Comparing disjoint blocks}\label{disjoint}

Call a $k$-full positive integer $m$ minimal if $m=u^k c$ with
$u\ge1$ and $c$ $k$-full implies $m=c$. Each $k$-full integer $n$ has
a unique representation $n=v^k m$ with $m$ minimal and $v\ge1$.
For existence choose the smallest such factor $m$. For uniqueness write
$v^k m=w^k m'$ and cancel $\gcd(v,w)^k$. If $u,t$ are the remaining
coprime bases, then $u^k m=t^k m'$, so $m=t^k c$ and $m'=u^k c$.
For any prime dividing $c$, at least one of $u,t$ is prime to it.
The corresponding $k$-full product forces the $k$-th power of that
prime to divide $c$. Thus $c$ is $k$-full, and minimality gives
$m=m'=c$ and $v=w$.

For any $1/(k+1)<\gamma<s$, the number of minimal factors at most $X$
is $O_{k,\gamma}(X^\gamma)$. Indeed the decomposition in Section~4
expresses each as $v^k$ times a $k$-full product of the $c_r^{k+r}$.
By minimality $v=1$. Apply the weight sum there with $u=\gamma$.

\newpage
\begin{lemma}\label{lemma:family}
Fix $1/(k+1)<\gamma<s$. For $1\le b\le q$, $1\le L\le D$ and
$X=q(D+L)$ one has
\[
   2\A(b+qD,q,L) \ \le\ \A(b,q,L) + O_{k,\gamma}(qX^\gamma).
\]
\end{lemma}

\begin{proof}
Both blocks consist of the integers congruent to $b$ modulo $q$ in
the respective ranges $(qD,qD+qL]$ and $(0,qL]$. For each minimal
$m\le X$ and representative $1\le r\le q$ with $m r^k\equiv b\bmod q$,
count the positive bases $v\equiv r\bmod q$ in the two ranges for
$m v^k$. By uniqueness these counts add without multiplicity.

Suppose the later block has $h\ge1$ such bases, with smallest $u$ and
largest $v$. Then $q(h-1)\le v-u$ and
\[
    m(v^k-u^k)<qL\le qD<m u^k .
\]
In particular $v^k<2u^k$. Since $k\ge2$, this gives $v^2<2u^2$
and $2v\le3u$. With $d=v-u$ we have $2d\le v$ and
$(2d)^2+u^2\le v^2$. Multiplying by $v^{k-2}$ yields
\[
      (2d)^k+u^k\le v^k,\qquad
      m\big(2q(h-1)\big)^k\le qL .
\]
The first $2(h-1)$ positive bases in this residue class are at most
$2q(h-1)$, hence all belong to the initial block. The comparison
also holds if $h=0$. Summing the rounding loss of at most two per
pair $(m,r)$ proves the lemma.
\end{proof}

The error involves the position of the later block. If that block
can compete with the initial one, the inverse bound controls this
position in terms of the block length. This is where the uniformity
in the initial term enters the proof of Theorem~\ref{finite}.

\begin{lemma}\label{lemma:dom}
For each $R\ge1$ there is an integer $T=T(k,R)$ such that for every
$1\le b\le q\le R$ with $\gcd(b,q)=1$ and every $T<L\le D$,
\[
                     \A(b+qD,q,L)<\A(b,q,L).
\]
\end{lemma}

\begin{proof}
By Theorem~\ref{inverse}, the initial block has at least $cL^s$
qualifying terms for all sufficiently large $L$, with $c=c(k,R)>0$.
If the later block has at least as many, the same theorem applied to
it gives $b+qD\le B L$ with $B=B(k,c)$. Hence $X\le(B+R)L$.
Lemma~\ref{lemma:family} would imply
\[
       cL^s\le\A(b,q,L)\ll_{k,R,\gamma} L^\gamma .
\]
Fix $\gamma$ strictly between $1/(k+1)$ and $s$.
The resulting contradiction for large $L$ is uniform in $b,q,D$.
\end{proof}

\newpage
\section{A finite set for all sufficiently large lengths}

\begin{proof}[Proof of Theorem~\ref{finite}]
A progression with $\A(a,q,N)<\A(1,1,N)$ is already strictly beaten
by the pair $(1,1)$. Otherwise Section~5 bounds $q$ by a constant $R$
depending only on $k$, once $N>R$. Enlarge $R$ to an integer.
Write
\[
             a=b+qj,\qquad 1\le b\le q,\quad j\ge0 .
\]
Take $T=T(k,R)$ from Lemma~\ref{lemma:dom}. Suppose $N>T$ and $j>T$.
If $j\ge N$, apply the lemma with $L=N,D=j$.
If $j<N$, cancel the common terms of the two progressions to obtain
\[
    \A(b,q,N)-\A(a,q,N)
       =\A(b,q,j)-\A(b+qN,q,j)>0
\]
by the lemma with $L=j,D=N$. In either case $(b,q)$ strictly beats
$(a,q)$. If $j\le T$, then $a\le R(1+T)$. Any integer $P$ larger
than $T$ and $R(1+T)$ therefore works.
\end{proof}

The condition $b\le r$ in Theorem~\ref{finite} will be useful.
If the dominating progression has step one, its initial term must
also be one. We next show that each fixed larger step loses to this
particular interval.

\section{Comparison with the first interval}\label{mult}

Fix $q>1$ and $1\le b\le q$ with $\gcd(b,q)=1$. Call $m\ge1$
admissible if $mv^k\equiv b\pmod q$ for some integer $v$.
In particular $\gcd(m,q)=1$. Put
\[
  W(T)=\sum_{u\in T}u^{-s},\qquad F(q)=\U(q)q^{s-1}.
\]
Suppose a finite set $T$ of positive $k$-full integers satisfies
\begin{align}
  W(T)&>F(q), \label{weight}\\
  x^k m u=y^k n v &\ \Longrightarrow\ u=v
  \quad(m,n\text{ admissible},\ u,v\in T,\ x,y\in\Z_{>0}).
  \label{separate}
\end{align}
For any fixed integer $J\ge0$ we claim
\begin{equation}\label{strict}
          \A(b,q,N)+J<Q_k(N)\qquad(N\text{ sufficiently large}).
\end{equation}
Let $S$ consist of the admissible minimal factors $m\le qN$.
Then $|S|\ll_{k,\gamma}(qN)^\gamma$ for $1/(k+1)<\gamma<s$.
For each such $m$, at most $\U(q)$ residue classes of positive bases
up to $(qN/m)^s$ can contribute to the progression. Hence
\[
      \A(b,q,N)\le F(q)N^s W(S)+\U(q)|S|.
\]
For a lower bound on $Q_k(N)$ take all $x^k m u\le N$ with
$m\in S$, $u\in T$ and $x\ge1$. All are $k$-full. An equality first
forces agreement of $u$ by \eqref{separate}. After cancellation the
uniqueness in Section~\ref{disjoint} determines $m$ and $x$. Therefore
\[
      Q_k(N)\ge W(T)N^s W(S)-|T||S|.
\]
Eliminating $W(S)$ gives
\[
  W(T)\A(b,q,N)\le F(q)Q_k(N)+
          \big(W(T)\U(q)+F(q)|T|\big)|S|.
\]
The error is $o(N^s)$ for fixed $q,T$. Since $Q_k(N)\ge N^s/2$,
\eqref{weight} proves \eqref{strict}.

\newpage
\section{Multipliers from the prime divisors of the step}\label{local}

For a prime power $X=p^e$ exactly dividing $q$, let
\[
             T_p=\{1\}\cup\{p^{k+i}:1\le i<k\}.
\]
Take $T$ to consist of all products of one element from each $T_p$.
The valuations at $p\mid q$, reduced modulo $k$, distinguish the
multipliers in \eqref{separate} because $m,n$ are prime to $q$.
Weights multiply, as does $F$ by the Chinese remainder theorem.
Thus it suffices to prove $R X^s<X W(T_p)$, where $R=\U(X)$.
Each term $X(p^{k+i})^{-1/k}=(X/p)p^{-i/k}$ is at least $X^{-i/k}$.
Pairing $i$ with $k-i$ and taking the arithmetic mean gives
\begin{equation}\label{packet}
 X W(T_p)\ge X+\sum_{i=1}^{k-1} X^{-i/k}
               \ge X+(k-1)/\sqrt X.
\end{equation}
The injection with a unit of order $d$ in Section~4 shows
$Rd\le k\varphi(X)$. For odd $p$ we have $R\le\min(k,X-1)$.
For $p=2$ we have $R\le 2k$ and $2R\le X$.

\paragraph{Odd primes.}
For $k\ge4$ and $X>4$, Bernoulli's inequality with exponent $k/4$
gives
\[
 R(X^{1/k}-1)\le k(X^{1/k}-1)\le 4(X^{1/4}-1)
 <1+\sqrt X-2/\sqrt X\le X-R+(k-1)/\sqrt X.
\]
Indeed the strict gap is $(X^{1/4}-2)^2+1-2/\sqrt X>0$. The last
inequality follows from $k\ge R$ and $R\le X-1$. This suffices
by \eqref{packet}. If $k=2$, use $2\sqrt X\le X$ for $X\ge4$ and
$2\sqrt3<3+1/\sqrt3$. For $X=3$, $k\ge3$, we have
$RX^s\le2\cdot3^{1/3}<3$. For $k=3$, $X\ge6$ use $3X^{1/3}\le X$.
Finally $3\cdot 5^{1/3}<5+2/\sqrt5$ handles $k=3$, $X=5$.

\paragraph{Powers of two.}
We exclude for now the case $k=2$, $X\ge8$. If $2R\le 2^k$, then
\[
             R^k\le(2R)^{k-1}\le X^{k-1},
\]
so $RX^s\le X<X W(T_2)$. This applies for $k\ge4$ by
$2R\le4k\le2^k$, for $k=3$ and $X\le8$, and for $k=2$ and $X\le4$.
When $k=3$ and $X\ge16$, we have $R^3\le 216\le X^2$.

Thus \eqref{weight} and \eqref{separate} hold for the product set
except possibly when $k=2$ and $8\mid q$.

\newpage
\section{The squarefull case at multiples of eight}

Suppose $k=2$ and $8\mid q$. For odd prime powers $X=p^e$ we have
$R_2(X)^2/X\le4/X$. This is at most one except possibly at $p=3$,
where it is at most $4/3$. For $X=2^e\ge8$, the bound $R_2(X)\le4$
gives $R_2(X)^2/X\le2$. Thus
\[
                         F(q)^2\le 8/3.
\]
Take $T=\{1,8,27,125\}$. Direct squaring gives
\[
 W(T)=1+\frac1{\sqrt8}+\frac1{\sqrt{27}}+\frac1{\sqrt{125}}
     >1+\frac{353+192+89}{1000}>\sqrt{8/3}.
\]
For admissible $m,n$ we have $m\equiv n\equiv b\pmod 8$, since every
odd square is $1$ modulo $8$. Suppose $x^2 m u=y^2 n v$, with
$u,v\in T$. The parity of the valuation at two shows that $u=8$
if and only if $v=8$. In the remaining case $u,v$ are both odd.
Cancel the square of $\gcd(x,y)$ to leave two coprime bases.
They have the same valuation at two and hence are both odd.
Reducing modulo $8$ gives $u\equiv v\pmod 8$, which distinguishes
$1,27,125$. This completes the proof of \eqref{separate} and therefore
of \eqref{strict} in all cases.

\section{Elimination of every larger step}\label{elim}

Consider first a fixed primitive pair $(a,q)$ with $q>1$.
Write $a=b+qJ$ with $1\le b\le q$. Shifting the initial block by
$J$ indices adds at most $J$ qualifying terms. By \eqref{strict},
\[
                   \A(a,q,N)<Q_k(N)
\]
for all sufficiently large $N$ depending on $k,a,q$. This argument for
a fixed pair is elementary and does not use a height estimate.

Let $P$ be given by Theorem~\ref{finite}. Impose these strict
inequalities simultaneously for the finitely many primitive pairs
with $a\le P$ and $2\le q\le P$. Take also $N>P$. A pair outside
$[1,P]^2$ is strictly beaten by some $(b,r)$ with $1\le b\le r\le P$.
If $r=1$ the latter pair is $(1,1)$. Otherwise it too loses strictly
to $(1,1)$. Consequently, for all sufficiently large $N$,
\begin{equation}\label{prune}
            a>P\ \text{or}\ q>1\quad\Longrightarrow\quad
            \A(a,q,N)<Q_k(N).
\end{equation}
The remaining task is to compare finitely many shifts of an interval.

\newpage
\section{Fixed gaps}\label{space}

We use the one-variable case of the joint radical estimate. For fixed
$D\ge1$ and $0<\eps<1$ it gives, for all sufficiently large $n$,
\begin{equation}\label{abc}
      n^{1-\eps}\ll_{D,\eps}\rad n\,\rad(n+D).
\end{equation}
Indeed, use the rational number $(n+D)/n$. After reduction its
numerator is at least $n/D$ and the difference of numerator and
denominator divides $D$. Only finitely many $n$ give a zero of the
exceptional polynomial, by injectivity of the ratios.

For $k\ge3$, two $k$-full numbers $n,n+D$ would give an upper bound
$O_D(n^{2/3})$ on the right. Taking $\eps=1/6$ excludes such pairs
for large $n$. In the squarefull case we need a corresponding assertion
for triples. The fixed-gap consequence of $abc$ is due to Granville
\cite[Theorem~7]{Gran}. See \cite{Triples} for a stronger spacing
bound. We give the direct argument used in the formalization.

\begin{lemma}\label{three}
Fix positive integers $a,b$. For all sufficiently large $x$, the three
integers $x,x+a,x+a+b$ cannot all be squarefull.
\end{lemma}

\begin{proof}
Put $z=x+a$ and $d=2a+2b$. Define
\[
  H=x^{2a}(z+b)^{2b},\qquad D=a^{2a}b^{2b},\qquad n=H-D .
\]
Then $n\to\infty$ with $x$. The polynomial
$(Z-a)^{2a}(Z+b)^{2b}$ has constant term $D$ and zero linear
coefficient. Thus $z^2\mid n$. We use only $z^2\mid abn$.
The formal proof obtains this directly by multiplying the congruences
$c(z+c)^j\equiv c^j(c+jz)\pmod{z^2}$ for $(c,j)=(-a,2a),(b,2b)$.

Put $w=abn/z^2$. Every prime factor of $n$ divides $z$ or $w$.
If all three integers are squarefull, then for large $x$,
\[
   \rad n\,\rad H
      \le w\,\rad z\,\rad x\,\rad(z+b)
      \ll_{a,b} n z^{-1/2}.
\]
As $n+D=H$, \eqref{abc} with $\eps=1/(4d)$ gives
\[
                 z^{1/2}\ll_{a,b} n^\eps\le (2z)^{1/4},
\]
using $H\le(2z)^d$ for large $x$. This is impossible.
\end{proof}

For each fixed $h\ge0$, there are only finitely many pairs or triples
of distinct positions in a window of length $h$. It follows that for
all large $N$ such a window starting at $N+1$ has at most one $k$-full
term for $k\ge3$ and at most two for $k=2$.

\newpage
\section{The choice of interval}\label{interval}

\begin{proof}[Proof of Theorem~\ref{exact}]
Take $N$ large enough for \eqref{prune} and for the spacing conclusions
of Section~\ref{space} for all lengths at most $\max(P,3)$. For every
$h\ge0$, splitting the first $N+h$ integers in two ways gives
\begin{equation}\label{shift}
       \A(1+h,1,N)-Q_k(N)=\A(N+1,1,h)-Q_k(h).
\end{equation}
By \eqref{prune} any possible maximizer has $q=1$ and $a=1+h\le P$.
In particular we can apply the window bounds to its gain on the right.

If $k\ge3$ and $h\ge1$, the shift loses at least the integer $1$
and gains at most one qualifying term. For $h\ge2^k$ it loses both
$1$ and $2^k$. Thus $h=0$ is optimal and a tie requires $a\le2^k$.

Suppose $k=2$. For $h\ge8$ the shift loses at least $1,4,8$ and
gains at most two squarefull terms. For $4\le h<8$ it loses at least
$1,4$, so cannot improve on $h=0$. Each of $h=1,2,3$ loses just $1$.
Among these three shifts the gain is largest at $h=3$, allowing ties.
Thus an improvement occurs precisely when two of $N+1,N+2,N+3$ are
squarefull. In that case $h=3$ improves the count by exactly one.
In every case $a\le8$ for a maximizing interval. Together with
\eqref{shift} this proves both \eqref{formula} and \eqref{ties}.

For $N=36t+1$ with $t\ge1$, the integers $N+1,N+2$ are divisible by
$2,3$, respectively, with exponent one. Hence $e_2(N)=0$.
In the other direction, take $N=x^2-2$ with $x^2-8z^2=1$ and
$x,z>0$. Both $N+1=8z^2$ and $N+2=x^2$ are squarefull. Starting at
$(x,z)=(3,1)$, the recurrence
\[
                       (x,z)\longmapsto(3x+8z,x+3z)
\]
preserves the equation and makes $x$ arbitrarily large. This gives
$e_2(N)=1$ for arbitrarily large $N$.
\end{proof}

\paragraph{Necessary lower bounds.}
The recurrence gives $(x,z)=(17,6)$ and $N=287$. Shifting by three
loses $1$ and gains $288=8\cdot 6^2$ and $289=17^2$. This illustrates
\eqref{shift}, which holds for every $N$. In fact, counting by prime
factorization gives
\[
  Q_2(287)=26,\quad A_2(4,1,287)=A_2(1,24,287)=27,\qquad
  Q_2(967)=A_2(1,24,967)=51.
\]
Thus step $24$ violates the strict inequality at both lengths, so
$L(2)\ge968$. For $k=3$ and $N=2186$, shifting by eleven loses
$1,8$ and gains $2187=3^7,2197=13^3$. Hence
$A_3(12,1,2186)=Q_3(2186)=27$. If Theorem~\ref{exact} applied,
this interval would win, contradicting $12>C_3=8$. Thus $L(3)\ge2187$.
These bounds concern the full theorem. The counts alone do not
establish global optimality at any of these lengths.

\newpage
\section{How often is the first interval the unique maximizer?}

Let $E_k(X)$ count the integers $1\le N\le X$ for which a positive
primitive pair $(a,q)\ne(1,1)$ satisfies $\A(a,q,N)\ge Q_k(N)$.
Thus $E_k(X)$ counts a tie with the initial interval as well as a strict
improvement. We count each length only once, regardless of how many
pairs meet this condition.

\begin{theorem}\label{freq}
Write $d=C_k-1$. There is an integer $L=L(k)$ such that for every
integer $X\ge0$,
\begin{equation}\label{fbound}
     Q_k(X+1)-1\le E_k(X)\le L+d\,Q_k(X+d).
\end{equation}
In particular there is a constant $D_k>0$ such that, for all
sufficiently large $X$,
\[
              \tfrac14 X^{1/k}\le E_k(X)\le D_k X^{1/k}.
\]
The first interval is the unique maximizer for a set of lengths of
natural density one.
\end{theorem}

\begin{proof}
Whenever $N+1$ is $k$-full, the shift by one replaces the qualifying
integer $1$ with another qualifying integer. Therefore $(2,1)$ matches
the first interval. This gives the lower bound in \eqref{fbound}.

Take $L$ as in Theorem~\ref{exact}. If $N\ge L$ contributes to $E_k(X)$,
there is a maximizing pair distinct from $(1,1)$. Indeed, if the
first interval is beaten, take the indicated maximizer $(4,1)$.
Otherwise any competing pair witnessing the tie is a maximizer.
By \eqref{ties} it is an interval with shift $1\le h\le d$. Since
$Q_k(h)\ge1$, at least one of $N+1,\ldots,N+d$ must be $k$-full.
Each such integer up to $X+d$ can witness at most $d$ lengths, giving
the upper bound.

Finally $Q_k(X)\ge X^s/2$ for $X\ge1$ by \eqref{eq:lower}, and
$Q_k(X+d)\le Q_k(X)+d\ll_k X^s$ by \eqref{decay}. This proves the
two-sided estimate. Since $s<1$, for every $\eps>0$ we have
$E_k(X)<\eps X$ for all sufficiently large $X$.
\end{proof}

For $k=2$ this gives order $\sqrt X$ for all lengths at which a
competitor at least matches the first interval. The lengths for which
the first interval is strictly beaten form a subset. Theorem~\ref{exact}
proves that this subset is infinite. We do not estimate the order of growth of that subset.

\newpage
\section*{Formal verification and attribution}

The supplement defines \texttt{apCount} as the cardinality of a
filtered set of indices $0\le j<N$. The definition of \texttt{Full}
quantifies over the prime divisors. The predicate \texttt{IsWinner}
compares the specified progression with every positive primitive
competitor at the same $k,N$. In \texttt{ExactMaximum}, the threshold
precedes the quantifiers over the length, first term and step.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\hline
Mathematical result & Lean proposition in \texttt{Progressions}\\
\hline
Theorem~\ref{exact}, formula, strictness and ties & \texttt{ExactMaximum}\\
Theorem~\ref{exact}, both cases infinitely often & \texttt{BothCases}\\
Theorem~\ref{main} & \texttt{APUpper}, \texttt{APLower}\\
Estimate \eqref{decay} and the uniform bound & \texttt{APDecay}, \texttt{APUniform}\\
Theorem~\ref{inverse} & \texttt{APInverse}, \texttt{APConverse}\\
Comparison with the first $N$ integers & \texttt{APRecords}\\
Theorem~\ref{finite} & \texttt{APFinite}\\
\hline
\end{tabular}
\end{center}

These ten assertions are combined in \texttt{MaximumStatement}.
The files \texttt{APResult.lean} and \texttt{APPeak.lean} collect
the supporting results. The modules beginning with \texttt{MX} contain
the strict comparison, the spacing argument and the final deduction.
In particular \texttt{MXResult.lean} states the complete result and
proves \texttt{from\_joint\_maximum} using \texttt{JointRadicalBound}
from \cite{Formal} as its sole mathematical premise.

\paragraph{Verification.}
The local sources were elaborated with Lean 4.34.1. The supplement uses
the \texttt{UnboundedVojta} export hosted by the MIT verification
project \cite{MIT} to supply the proof of that premise.
In a local run the Lean 4.36.0 kernel accepted the upstream proof,
894 additional declarations and the application
\texttt{Progressions.verifiedMaximum} at trust level zero. The only
axioms are \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.

The file \texttt{MXFrequency.lean} proves \texttt{AdditionalStatement}
from \texttt{MaximumStatement}. It covers \eqref{fbound}, the order of growth,
density zero and the finite examples in Section~\ref{interval}.
The theorem \texttt{finiteObstructions} proves both lower bounds
independently of the geometric input. It uses kernel reduction of a
count based on prime factorization, proved equal to \texttt{apCount}.
A second kernel run checked the supplementary implication composed
with \texttt{from\_joint\_maximum} using the same main export.

The MIT page lists the upstream target. We checked the use of
\texttt{jointRadicalBound} in this application locally.

The separate archive \texttt{Lean-sorgenti.zip} contains the Lean sources
and instructions for reproducing both checks.

\paragraph{Human and AI contributions.}\label{ai-use}
Federico Fidanza and GPT 6.3-astra (OpenAI) collaborated on this manuscript.
Fidanza proposed exploring arithmetic tensor geometry and requested a
stronger result and Lean verification. GPT 6.3-astra selected the problem,
developed the proof, wrote the Lean code and scripts, ran the checks,
researched the references and drafted the paper. AI reviews prompted
stricter checks, suggested the finite bounds and drew attention to
\cite{PM}. As of 16 December 2026 the human contributor reports having
checked and understood parts of the work. The bibliography includes
unrefereed preprints. Priority and exposition require separate assessment.

\newpage
\begingroup\small
\setlength{\parskip}{0pt}

\endgroup
\end{document}